\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=5.95in,textheight=8.55in,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Antiferromagnetic biclique maximization for cubic graphs},
  pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\newcommand{\E}{\mathbb E}

\newcommand{\one}{\mathbf 1}
\newcommand{\B}{\mathcal B}
\newcommand{\nT}{\tau}
\newcommand{\Z}{\mathcal Z}

\title[Antiferromagnetic biclique maximization]{Antiferromagnetic biclique maximization\\for cubic graphs}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\subjclass[2020]{Primary 05C35, 05C60. Secondary 05C30, 82B20}
\keywords{Graph homomorphisms, cubic graphs, partition functions, antiferromagnetic models}
\begin{document}
\raggedbottom
\begin{abstract}
Let $H$ be a real symmetric matrix with nonnegative entries and a single
positive eigenvalue, counted with multiplicity. For the spin partition
function $Z$ of any finite simple cubic graph $G$, we prove
\[
 Z(G,H)^6\le Z(K_{3,3},H)^{|V(G)|}.
\]
This proves the degree-three case of the regular conjecture of Sah,
Sawhney, Stoner and Zhao. Unless $H$ has rank one, we obtain a
multiplicative loss for each triangle and a stability bound exponential
in the number of vertices outside $K_{3,3}$ components. We determine
the optimal exponential rate up to absolute constant factors, uniformly
in the number of spins and the interaction. The key estimate bounds a
four-cycle with a common neighbour after a diagonal normalization of
$H$. We then extend the biclique induction to graphs in which all
vertices on triangles have degree three and carry the same normalized
measure. A simultaneous deletion of two vertices handles components
partitioned into triangles.
\end{abstract}
\maketitle

\section{The result}

For a finite simple graph $G$ and a real symmetric entrywise nonnegative
matrix $H$ indexed by a finite spin set $S$, put
\[
 Z(G,H)=\sum_{f:V(G)\to S}\ \prod_{uv\in E(G)} H_{f(u)f(v)}.
\]
Diagonal entries of $H$ are allowed. Call $H$ antiferromagnetic if it has
exactly one positive eigenvalue, counted with multiplicity. The same inequality
also holds trivially for the zero matrix.

\begin{theorem}\label{thm:main}
For every finite simple $3$-regular graph $G$ and every
antiferromagnetic $H$,
\begin{equation}\label{eq:main}
 Z(G,H)^6\le Z(K_{3,3},H)^{|V(G)|}.
\end{equation}
In fact, if $\rank H>1$, there is an $\eta=\eta(H)\in(0,1)$ such that
\begin{equation}\label{eq:strict}
 Z(G,H)\le \eta^{\nT(G)} Z(K_{3,3},H)^{|V(G)|/6},
\end{equation}
where $\nT(G)$ is the number of triangles of $G$.
\end{theorem}

Disjoint unions of copies of $K_{3,3}$ attain equality in
\eqref{eq:main}. For rank one every cubic graph gives equality, as
is seen by writing $H_{ij}=a_i a_j$ with $a_i\ge0$. The theorem does
not require connectedness or strictly positive entries.

We can also characterize equality and quantify the loss away from
the maximizing components. For cubic graphs, Davies, Jenssen, Perkins
and Roberts~\cite[Proposition 23]{DJPR} proved stability for the
antiferromagnetic Potts model. The following estimate applies to
the entire matrix class in Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:stability}
Let $u(G)$ be the number of vertices in components of $G$ that are
not isomorphic to $K_{3,3}$. For each antiferromagnetic $H$ of rank
greater than one, there is a $0<\delta(H)<1$ such that every finite
simple cubic graph $G$ satisfies
\[
 Z(G,H)\le\delta(H)^{u(G)} Z(K_{3,3},H)^{|V(G)|/6}.
\]
In particular, equality in \eqref{eq:main} holds exactly for disjoint
unions of copies of $K_{3,3}$, including the empty union.
\end{theorem}

The next result measures the rate using just a variational quantity
and the partition function of the benchmark. Put
\[
 c(H)=\max_{\substack{x\ge0\\\sum_i x_i^{3/2}=1}} x^{\mathsf T}Hx,
 \qquad
 \kappa(H)=\frac{Z(K_{3,3},H)}{c(H)^9}.
\]

\begin{theorem}\label{thm:rate}
For every antiferromagnetic $H$, we have $1\le\kappa(H)\le16$,
with $\kappa(H)=1$ exactly at rank one. For rank greater than one,
one may take
\[
 \delta(H)=\kappa(H)^{-1/2^{30}}
\]
in Theorem~\ref{thm:stability}. Conversely, every admissible choice
of $\delta(H)$ is at least $\kappa(H)^{-7/48}$.
\end{theorem}

Thus the best possible $-\log\delta(H)$ is comparable to
$\log\kappa(H)$, even as the latter tends to zero. No optimization
of the numerical constants is intended.

Sah, Sawhney, Stoner and Zhao~\cite[Conjecture 1.16]{SSSZ} proposed
the bound
\begin{equation}\label{eq:sssz}
 Z(G,H)\le \prod_{uv\in E(G)}
 Z(K_{d_u,d_v},H)^{1/(d_ud_v)}
\end{equation}
for antiferromagnetic models and graphs without isolated vertices,
where $d_v=\deg_G(v)$. Their triangle-free theorem
\cite[Theorem 1.12]{SSSZ} permits arbitrary nonnegative interactions.
Their results also cover two spins and semiproper colourings.
Lee, Oh and Seo~\cite[Conjecture 1.5 and Theorem 1.6]{LOS} state the
regular question separately and prove a comparison with the bipartite
double cover for clique blow-ups of bipartite graphs, including complete
graphs. The clique-minimization theorem of Lee and Seo~\cite{LS} gives
a lower bound.

Kripner, Rozho\v n, \v S\'amal, \v Sindel\'a\v r and Z\'ame\v cn\'ik~\cite{KRS}
disproved \eqref{eq:sssz} for an irregular graph. Section~\ref{sec:irregular}
explains the role of the three degrees in their example. In the present
problem every edge in \eqref{eq:sssz} contributes the same factor,
with exponent $1/9$. There are $3|V(G)|/2$ edges. This gives precisely
\eqref{eq:main} after raising to the sixth power. Our conclusion concerns
degree three. We do not assume a double-cover comparison or address
all regular degrees.

The proof has two parts. We first change the spin measure so that the
interaction has constant row means. A fourth-moment estimate then controls
the cost of an edge between two neighbours of the same deleted vertex.
The second part is an induction with variable vertex measures. The
deletion order keeps the original measure at every vertex that still
belongs to a triangle. This makes it possible to use just one new
matrix estimate throughout the induction. For stability, two successive
deletions at distance two detect the loss in a local H\"older inequality.

\section{Normalization}\label{sec:normal}

For a kernel $W$ and nonnegative measures $m_v$ on $S$, write
\[
 \Z(G;W,m)=\sum_{f:V(G)\to S}
 \prod_{v\in V(G)}m_v(f(v))\prod_{uv\in E(G)}W(f(u),f(v)).
\]
If all $m_v$ equal $\mu$, we write $\Z(G;W,\mu)$. All integrals
below are finite sums.

\begin{lemma}\label{lem:normal}
Let $H$ be antiferromagnetic. After deleting its zero rows and
corresponding columns, there are
$c>0$ and $a_i>0$ with $\sum_i a_i^3=1$ such that
\[
 \mu_i=a_i^3,\qquad W(i,j)=\frac{H_{ij}}{c a_i a_j},
 \qquad \sum_j\mu_j W(i,j)=1.
\]
On $L^2(\mu)$ let $J$ have constant kernel $1$. Then $A=J-W$ is
positive semidefinite and annihilates constants. For every cubic $F$,
\begin{equation}\label{eq:scale}
 Z(F,H)=c^{|E(F)|}\Z(F;W,\mu).
\end{equation}
\end{lemma}

\begin{proof}
A spin in a zero row has zero contribution at any vertex of positive
degree. Removing it only deletes a zero eigenvalue. It also preserves
$c(H)$, since any mass there at a positive maximum could be dropped
and the other coordinates rescaled to increase the objective.
On the remaining coordinates maximize $x^{\mathsf T}Hx$ subject to $x\ge0$ and
$\sum_i x_i^{3/2}=1$. The maximum $c$ exists by compactness and is
positive since $H$ is nonzero and nonnegative. For a maximizer $x$,
differentiate
\[
 \frac{(x+t e_i)^{\mathsf T}H(x+t e_i)}
      {\big(\sum_j (x_j+t\one_{j=i})^{3/2}\big)^{4/3}}
\]
at $t=0$. The derivative is $2(Hx)_i-2c\sqrt{x_i}$. It vanishes if
$x_i>0$. At $x_i=0$ the right derivative is nonpositive by maximality
and nonnegative by the sign of $H$, so it too vanishes.
Thus $Hx=c\sqrt x$ coordinatewise. No edge of the support of $H$ joins
a zero coordinate to a positive one. A nonempty block on the zero
coordinates would be nonzero, hence would have a positive eigenvalue
in addition to the one on the support of $x$. This proves $x>0$.

Set $a_i=\sqrt{x_i}$. The row identity follows from the equation for
$Hx$. In the orthonormal coordinate basis the matrix of $W$ on
$L^2(\mu)$ is $c^{-1}\operatorname{diag}(\sqrt a)H
\operatorname{diag}(\sqrt a)$. It has one positive eigenvalue by
congruence, and the constant function $\one$ is an eigenvector of
eigenvalue $1$. On its orthogonal complement $W$ is nonpositive,
as required. Finally each vertex collects three factors of $a_i$,
giving \eqref{eq:scale}. Both sides of \eqref{eq:main} collect the
factor $c^{9|V(G)|}$.
\end{proof}

From now on products and powers of kernels denote composition with
respect to $\mu$. In particular,
\[
 A^2(i,j)=\sum_k\mu_k A(i,k)A(k,j),\qquad
 \tr A=\sum_i\mu_i A(i,i)\le 1.
\]
Positivity and $W(i,i)\ge0$ imply $0\le A(i,i)\le1$ and
$|A(i,j)|\le 1$. Let $\lambda$ be the largest eigenvalue of $A$ and put
\[
 s=\tr A^4,\qquad K=\Z(K_{3,3};W,\mu).
\]
We have $0\le\lambda\le1$, and $s>0$ precisely when $\rank H>1$.

\section{The four-cycle with a common neighbour}\label{sec:wheel}

Write $\E$ for expectation over independent spins with law $\mu$,
unless a different measure is indicated. Let $\mu^x(i)=\mu_i W(x,i)$,
a probability measure. Define
\[
 R(x)=\Z(K_{2,2};W,\mu^x).
\]
Thus $\E_x R(x)$ is the partition function of a four-cycle with a fifth
vertex adjacent to all four vertices, all with measure $\mu$. Rooting
that graph at the fifth vertex gives the factor needed later in the proof.

\begin{proposition}\label{prop:wheel}
With $C=1+22/(3\sqrt{3})<16/3$, we have
\begin{equation}\label{eq:wheel}
 K\ge (1+3s)^2,\qquad
 \E_x R(x)\le 1+Cs\le K^{8/9}.
\end{equation}
The last inequality is strict if $s>0$.
\end{proposition}

\begin{proof}
Put $T(x,y,z)=\E_u W(x,u)W(y,u)W(z,u)$. The row identity gives
$\E T=1$ and summing over one side gives $K=\E T^3$. By
Cauchy--Schwarz, $K\ge(\E T^2)^2$. Since $W^2=J+A^2$,
\[
 \E T^2=\E_{u,v}\big(1+A^2(u,v)\big)^3\ge 1+3s.
\]
Indeed the linear term vanishes, the second moment of $A^2(u,v)$
is $s$, and the third moment is nonnegative. The latter equals
$\E_{i,j,k}(\E_u A(u,i)A(u,j)A(u,k))^2$ by expansion.

For the other estimate let $D_x$ be multiplication by $W(x,\cdot)$.
The trace formula for the cycle gives
\[
 R(x)=\tr\big((D_x^{1/2}W D_x^{1/2})^4\big).
\]
The matrix inside the fourth power is $uu^*-L$, where
$u=D_x^{1/2}\one$ is a unit vector and $L=D_x^{1/2}A D_x^{1/2}$
is positive semidefinite. The positive spectrum of $uu^*-L$ consists
of at most one eigenvalue, bounded by $1$. The positive eigenvalues
of $L-uu^*$ are bounded in decreasing order by the corresponding
eigenvalues of $L$, by the min--max principle. Hence
\begin{equation}\label{eq:remove}
 R(x)\le 1+\tr L^4=1+\tr\big((A D_x)^4\big).
\end{equation}

Let $P=I-J$ and $B_x=P(D_x-I)P$. As $A=PA=AP$, we can insert $P$
on both sides of every $D_x$ in the cyclic trace. Since
$PD_xP=I+B_x-J$ and $AJ=JA=0$, we may replace $D_x$ there by $I+B_x$. For real self-adjoint $X,Y$, the Hilbert--Schmidt
Cauchy--Schwarz inequality gives
\begin{align*}
 \tr((XY)^4)&\le \tr((XY)^2(YX)^2)
  =\tr\big((YX^2Y)(XY^2X)\big)\\
 &\le \tr\big((X^2Y^2)^2\big)\le \tr(X^4Y^4).
\end{align*}
The two middle factors $YX^2Y$ and $XY^2X$ have equal squared
Hilbert--Schmidt norms by cyclicity. Therefore
\[
 \tr\big((A D_x)^4\big)\le \tr\big(A^4(I+B_x)^4\big).
\]
The spectrum of $B_x$ lies in $[-1,1]$, since $D_x-I$ multiplies by
$-A(x,\cdot)$. We have $\E_x B_x=0$ and
$(1+b)^4\le 1+4b+11b^2$ for $|b|\le1$. Applying this scalar inequality
spectrally and taking the trace against $A^4\succeq 0$ gives
\begin{equation}\label{eq:variance}
 \E_x R(x)\le 1+s+11\tr(A^4\E_x B_x^2).
\end{equation}

The projection in $B_x$ is important. Write $M_g$ for multiplication
by $g$, and put $g(i)=A^2(i,i)$. Expanding the middle $P=I-J$ yields
\begin{equation}\label{eq:compression}
 \E_x B_x^2=P M_g P-A^2\preceq\lambda P-A^2.
\end{equation}
In fact the $I$ term before the outside projections multiplies by
$\E_x A(x,i)^2$. The $J$ term has kernel
$\E_x A(x,i)A(x,j)=A^2(i,j)$, which the outside projections preserve.
Moreover $A^2\preceq\lambda A$, so $g(i)\le\lambda A(i,i)\le\lambda$.
Here the diagonal of a kernel at $i$ is its orthonormal matrix diagonal
divided by $\mu_i$.

Now $s\le\lambda^3\tr A\le\lambda^3$ and
$\tr A^6\ge\lambda^6\ge\lambda^3s$. Inserting \eqref{eq:compression}
in \eqref{eq:variance} gives
\[
 \E_x R(x)\le 1+s+11(\lambda s-\tr A^6)
 \le 1+\big(1+11(\lambda-\lambda^3)\big)s\le 1+Cs,
\]
using $\max_{0\le t\le1}(t-t^3)=2/(3\sqrt3)$. Finally
$1+(16/3)s\le(1+3s)^{16/9}\le K^{8/9}$ by convexity and the first
bound in \eqref{eq:wheel}.
\end{proof}

For later use define
\begin{equation}\label{eq:eta}
 \eta=\max\left\{ K^{-1/6},\ \frac{(1+Cs)^{1/4}}{K^{2/9}}\right\}.
\end{equation}
Thus $0<\eta\le1$, with strict upper bound when $s>0$. In particular
\begin{equation}\label{eq:local-wheel}
 \|R^{1/4}\|_{L^3(\mu)}
 \le (\E R)^{1/4}\le \eta K^{2/9}.
\end{equation}

\section{Edge factors and conditioning}\label{sec:factors}

Let $B_{a,b}(m,n)$ denote the partition function of $K_{a,b}$ with
measure $m$ on each of the $a$ vertices in the first class and $n$
on each of the $b$ vertices in the second. The interaction is always
$W$. In a graph with measures $m_v$ define
\begin{equation}\label{eq:cost}
 k(v,u)=B_{d_u,d_v}(m_v,m_u)^{1/(d_vd_u)},\qquad
 \B(G,m)=\prod_{uv\in E(G)} k(v,u)
          \prod_{v:\,d_v=0}m_v(S).
\end{equation}
The class with measure $m_v$ has $d_u$ vertices, each of degree $d_v$.
The factor is symmetric in $u,v$. Measures need not be probability
measures.

Here is the part of the induction of Sah et al.~\cite[Lemma 3.3]{SSSZ}
that deals with a path of length two. We give the finite-sum argument
to specify the degree and measure conventions.

\begin{lemma}[Sah--Sawhney--Stoner--Zhao]\label{lem:path}
Suppose $w,v,u$ have degrees $r,d,e$ and measures $m_w,m_v,m_u$,
respectively, with $d\ge2$ and $1\le e\le r$. Set
$m_v^x(i)=m_v(i)W(x,i)$ and
$k_x(v,u)=B_{e,d-1}(m_v^x,m_u)^{1/(e(d-1))}$. Then
\begin{equation}\label{eq:path}
 \|k_x(v,u)\|_{L^{r(d-1)}(m_w)}
 \le k(v,u)\, k(w,v)^{1/(d-1)}.
\end{equation}
\end{lemma}

\begin{proof}
Let $q=r/e\ge1$. For $z=(z_1,\ldots,z_e)$, put
$h_x(z)=\prod_{j=1}^e W(x,z_j)$,
$g(z)=\int h_y(z)\,dm_u(y)$, and $\pi=m_v^{\otimes e}$.
For $0\le i\le d$ set
\[
 M_i=\int\left(\int g(z)^{d-i}
             \prod_{j=1}^i h_{x_j}(z)\,d\pi(z)\right)^q
             dm_w^{\otimes i}(x).
\]
We interpret a zeroth power as $1$. Expanding the definitions gives
\begin{align*}
 M_0&= B_{e,d}(m_v,m_u)^q, &
 M_d&= B_{d,r}(m_w,m_v),\\
 M_1&=\int k_x(v,u)^{r(d-1)}\,dm_w(x).
\end{align*}
For $M_d$ the inner integral factors over the $e$ coordinates of $z$
and $e q=r$. Thus \eqref{eq:path} follows from
$M_1\le M_0^{1-1/d}M_d^{1/d}$.

We verify log-convexity. For $1\le i<d$ fix $x_1,\ldots,x_{i-1}$ and set
$d\nu=g^{d-i-1}\prod_{j<i} h_{x_j}\,d\pi$. Let $a=\int g^2\,d\nu$,
$b(x)=\int g h_x\,d\nu$ and $c(x,y)=\int h_x h_y\,d\nu$.
For any nonnegative $f$, Cauchy--Schwarz in $\nu$ gives
\[
 \left(\int b f\,dm_w\right)^2
 \le a\iint c(x,y)f(x)f(y)\,dm_w(x)dm_w(y).
\]
If $\|f\|_{q'}\le1$, the right side is at most
$a\|c\|_{L^q(m_w\otimes m_w)}$ by H\"older, where $q'$ is the
conjugate exponent, possibly infinite. Taking the supremum and raising
to $q$ yields
\[
 \left(\int b^q\,dm_w\right)^2
 \le a^q\iint c(x,y)^q\,dm_w(x)dm_w(y).
\]
Integrate the square-root inequality over the fixed spins and apply
Cauchy--Schwarz again. This gives $M_i^2\le M_{i-1}M_{i+1}$.
The endpoint interpolation follows, also when some term is zero
by propagation of zeros to the interior.
\end{proof}

\begin{definition}
Call $(G,m)$ admissible if $G$ is simple of maximum degree at most three,
each $m_v$ is nonnegative and finite, and every vertex on a triangle
has degree three and measure $\mu$.
\end{definition}

\begin{theorem}\label{thm:variable}
For every admissible $(G,m)$,
\begin{equation}\label{eq:induction}
 \Z(G;W,m)\le \eta^{\nT(G)}\B(G,m).
\end{equation}
\end{theorem}

\begin{proof}
We induct on the number of vertices. With no edges the assertion is
an identity. Isolated vertices simply contribute their masses.
Also, all factors in \eqref{eq:induction} multiply over components,
so we may work in a connected graph with an edge.

\smallskip\noindent
\emph{Deleting one vertex.}
Choose a vertex $w$ of maximum degree $r$ for which no neighbour of
$w$ lies on a triangle of $G-w$. We first prove the induction step
whenever such a vertex exists. Condition on the spin $x$ at $w$,
write $N=N_G(w)$, and replace $m_v$ by $m_v^x$ for each $v\in N$.
The remaining graph is admissible, since only the neighbours of $w$
change degree or measure. If $h$ is the number of edges within $N$,
exactly $h$ triangles disappear. The induction hypothesis therefore
leaves us to prove
\begin{equation}\label{eq:local}
 \int \B(G-w,m^x)\,dm_w(x)\le \eta^h\B(G,m).
\end{equation}

All factors away from $N\cup\{w\}$ are unchanged and can be put
outside the integral. Apply H\"older to the remaining factors. We assign
reciprocal exponents whose sum is $1$, with $1/r$ coming from each
$v\in N$.
\begin{itemize}
\item If $d_v=1$, use the whole $1/r$ for its new mass
$\int W(x,i)\,dm_v(i)$. Its $L^r(m_w)$ norm is $k(w,v)$.
\item If $d_v\ge2$, assign $1/(r(d_v-1))$ to each surviving incident
edge. For an edge $vu$ to a vertex $u$ outside $N\cup\{w\}$, this
gives \eqref{eq:path}, since $d_u\le r$. Its bound accounts for
$k(v,u)$ and the power $1/(d_v-1)$ of $k(w,v)$.
\item For an edge $vv'$ inside $N$, the three vertices $w,v,v'$ lie
on a triangle, so they all have degree three and measure $\mu$.
Each end assigns $1/6$, for a total of $1/3$. The new factor is
$R(x)^{1/4}$. By \eqref{eq:local-wheel} its $L^3(\mu)$ norm is at most
\[
 \eta K^{2/9}
 =\eta\,k(v,v')\,k(w,v)^{1/2}k(w,v')^{1/2}.
\]
\end{itemize}
In the product each old incident factor $k(w,v)$ occurs to total
power one. This proves \eqref{eq:local}, including the case of zero
factors without division.

\smallskip\noindent
\emph{Choosing the vertex.}
In a triangle-free graph any maximum-degree vertex works. If two
triangles meet, they share an edge since the maximum degree is three.
Write $wz$ for that edge and $u,v$ for the opposite vertices. If $u,v$
are nonadjacent, delete $w$. In the remaining graph $z$ is adjacent
only to $u,v$, which are nonadjacent. Each of $u,v$ is adjacent to $z$
and one vertex other than $u,v,z$, so neither can lie on a triangle.
If $u,v$ are adjacent, the component is $K_4$. For this case, conditioning
on a spin $x$ leaves a triangle under $\mu^x$. Its partition function is
$\tr((uu^*-L)^3)$ in the notation of \eqref{eq:remove}. The only
possible positive eigenvalue is at most one, so this trace is at most
one. Consequently the $K_4$ partition function is at most
$1\le\eta^4 K^{6/9}$, as required.

Suppose now that all triangles are disjoint. If some triangle has
an edge leading to a vertex off all triangles, delete the endpoint
on the triangle. This destroys the triangle and leaves no neighbour
on a surviving triangle. In each case the chosen vertex has degree three, hence maximum degree.

\smallskip\noindent
\emph{Deleting an adjacent pair.}
The only remaining connected case has a partition into triangles. Indeed, each vertex on a triangle has its third neighbour on another triangle,
so their union is a union of components. Choose an edge $wt$ between
distinct triangles and let $U=N(w)\setminus\{t\}$,
$V=N(t)\setminus\{w\}$. The two disjoint pairs each span an edge. There are $k\in\{0,1,2\}$ edges from $U$ to $V$, forming a
matching. Each pair has $2-k$ edges to the rest of the graph
(Figure~\ref{fig:pair}).

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\newcommand{\twotriangles}[1]{%
\begin{picture}(112,65)
\put(20,22){\line(0,1){36}}
\put(92,22){\line(0,1){36}}
\put(20,22){\line(1,1){18}}
\put(20,58){\line(1,-1){18}}
\put(74,40){\line(1,1){18}}
\put(74,40){\line(1,-1){18}}
\put(38,40){\line(1,0){36}}
\ifnum#1>0
  \put(20,58){\line(1,0){72}}
\else
  \put(5,58){\line(1,0){15}}\put(92,58){\line(1,0){15}}
\fi
\ifnum#1>1
  \put(20,22){\line(1,0){72}}
\else
  \put(5,22){\line(1,0){15}}\put(92,22){\line(1,0){15}}
\fi
\multiput(20,22)(0,36){2}{\circle*{3.5}}
\multiput(92,22)(0,36){2}{\circle*{3.5}}
\multiput(38,40)(36,0){2}{\circle*{5.5}}
\put(40,31){\makebox(0,0){$w$}}\put(72,31){\makebox(0,0){$t$}}
\put(11,40){\makebox(0,0){$U$}}\put(101,40){\makebox(0,0){$V$}}
\put(56,7){\makebox(0,0){$k=#1$}}
\end{picture}}
\small
\twotriangles{0}\hfill\twotriangles{1}\hfill\twotriangles{2}
\caption{Delete $w$ and $t$ together. The two vertical edges remain,
as do the $k$ horizontal edges between the pairs. Short segments lead
to vertices outside the drawing.}\label{fig:pair}
\end{figure}

Fix spins $x,y$ at $w,t$ and delete both vertices. The measure on
$U$ becomes $\mu^x$ and that on $V$ becomes $\mu^y$. These four vertices
now have degree two and belong to no triangle. All remaining triangles
are untouched, so induction applies with two fewer triangles.

Define
\[
 B(x)=B_{3,2}(\mu^x,\mu),\qquad
 D(x,y)=B_{2,2}(\mu^x,\mu^y).
\]
By restoring one vertex in the first identity below, and two vertices
together with their joining edge in the second, we have
\begin{equation}\label{eq:complete}
 \E_x B(x)=K,\qquad \E_{x,y}W(x,y)D(x,y)=K.
\end{equation}
Indeed each factor $W(x,i)$ adds an edge from the fixed vertex $x$ to
a copy of $i$ on the opposite side. Both restorations yield $K_{3,3}$.

The two edges internal to the pairs contribute $R(x)^{1/4}$ and
$R(y)^{1/4}$. The $k$ edges between the pairs each contribute
$D(x,y)^{1/4}$, and the $2-k$ edges leaving either pair have factors
$B(x)^{1/6}$ or $B(y)^{1/6}$. The external endpoints still have degree
three and measure $\mu$, even if some coincide. The integral of changed
factors, including the deleted edge $wt$, is therefore
\begin{equation}\label{eq:pair}
 I=\E_{x,y} W(x,y) D(x,y)^{k/4} f(x)f(y),\qquad
 f(x)=R(x)^{1/4}B(x)^{(2-k)/6}.
\end{equation}

Let $p=1-k/4$. Use H\"older on the probability measure
$W(x,y)\,d\mu(x)d\mu(y)$ and \eqref{eq:complete}, omitting the $D$
factor for $k=0$. Since $J-W\succeq0$, for any real $g$ we have
$\E_{x,y} W(x,y)g(x)g(y)\le(\E g)^2$. Hence
\begin{align*}
 I&\le K^{k/4}
 \big(\E_{x,y} W(x,y) f(x)^{1/p}f(y)^{1/p}\big)^p\\
 &\le K^{k/4}\big(\E f^{1/p}\big)^{2p}
 \le K^{k/4}(\E R)^{1/2}(\E B)^{(2-k)/3}\\
 &\le \eta^2 K^{k/4+4/9+(2-k)/3}.
\end{align*}
The third inequality uses $1/4+(2-k)/6\le p$, with any unused
reciprocal exponent applied to the constant one. Before deletion
there were $5$ edges incident to $w$ or $t$, the two internal edges,
$k$ crossing edges and $2(2-k)$ edges leaving the pairs. Thus the
affected factors originally gave $K^{(11-k)/9}$. Since
\[
 \frac{11-k}{9}-\left(\frac{k}{4}+\frac49+\frac{2-k}{3}\right)
 =\frac{4-k}{36}>0
\]
and $K\ge1$, this proves the required estimate with a factor $\eta^2$.
This completes the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use Lemma~\ref{lem:normal} and give every vertex measure $\mu$.
Theorem~\ref{thm:variable} yields the factor $K^{1/9}$ on each of
$3|V(G)|/2$ edges. Restore the common scalar factor by
\eqref{eq:scale}. The empty graph contributes one. For rank greater
than one, $s>0$ and \eqref{eq:eta} gives $\eta<1$.
\end{proof}

\section{Stability and equality}\label{sec:stability}

We work with the normalized model of Lemma~\ref{lem:normal}, with zero
rows removed, and assume $\rank H>1$. Theorem~\ref{thm:variable}
already gives a loss at every triangle. Away from triangles we will
recover a loss from the equality condition in H\"older's inequality.

\subsection{Two spins in the same class of a biclique}

Let $U(x,y)$ be the partition function of $K_{3,3}$ with two vertices
in the same class fixed to $x,y$, omitting their mass factors. Then
\[
 U(x,y)=\E_z\left(\E_i W(x,i)W(y,i)W(z,i)\right)^3,
 \qquad \E_y U(x,y)=B(x),\qquad \E_x B(x)=K,
\]
where $B$ is as in \eqref{eq:complete}. Every row of $W$ is nonzero,
so $U(x,x)>0$ and $B(x)>0$. Set
\begin{equation}\label{eq:affinity}
 b(y)=\frac{B(y)}K,\quad p_x(y)=\frac{U(x,y)}{B(x)},\quad
 h(x)=\E_y\sqrt{p_x(y)b(y)},\quad
 \rho=\E_x b(x)h(x)^{1/3}.
\end{equation}
Both $b$ and $p_x$ are probability densities relative to $\mu$.
Cauchy--Schwarz gives $0<h(x)\le1$, with equality at the upper
endpoint precisely when $p_x=b$. If this held for all $x$, then
$U(x,y)=B(x)B(y)/K$ would have rank one.

To rule this out, expand the cube in $U$. It is the Gram matrix of
the functions $F_x(i,j,k)=W(x,i)W(x,j)W(x,k)$ under the nonnegative
measure
\[
 \mu_i\mu_j\mu_k\,\E_z W(z,i)W(z,j)W(z,k).
\]
Every diagonal triple $(i,i,i)$ has positive mass. Rank one would
make all the nonzero $F_x$ proportional there. Taking cube roots
would make the rows of $W$ proportional, contradicting $\rank W>1$.
Consequently $0<\rho<1$.

\subsection{A strict two-step estimate}

Suppose $w,t$ are at distance two in an admissible graph. Assume all
vertices within distance two of either have degree three and measure
$\mu$, and none lies on a triangle. Suppose there is a path $t v z$
with $v,z\notin N(w)$ and $z\ne t$. Delete $w$ and then $t$ as in
the one-vertex step, with spins $x,y$. Let $\B_x$ and $\B_{xy}$ be
the successive values of \eqref{eq:cost}, and $\B_0$ its initial value.
We claim
\begin{equation}\label{eq:two-deletions}
 \E_{x,y}\B_{xy}\le \rho\B_0.
\end{equation}
Both deletions preserve admissibility and the triangle count.
At the first deletion nine factors $K^{1/9}$ are replaced by six
factors $B(x)^{1/6}$. Hence $\B_x=b(x)\B_0$.

Consider the H\"older step for the second deletion. Choose a common
neighbour $u$ of $w,t$ and denote its third neighbour by $a$.
After deleting $w$, vertex $u$ has degree two and measure $\mu^x$.
The vertex $a$ is in neither neighbourhood, since there are no
triangles at the two centres. The two factors for $tu,ua$ are
$B(x)^{1/6}$ each. The surviving edge $ua$ has new factor
$U(x,y)^{1/3}$, by fixing two spins on the same side of $K_{3,3}$.
Thus it uses reciprocal exponent $1/3$ and its new factor divided by
the assigned old factors is $p_x(y)^{1/3}$.

For the edge $vz$ the old factor is $K^{1/9}$, and half the exponent
of the factor for $tv$ is assigned to it. Its new factor is
$B(y)^{1/6}$. It uses reciprocal exponent $1/6$ and its corresponding
ratio is $b(y)^{1/6}$. These statements also hold if $z=a$.
In the H\"older product, group these two ratios as
\[
 p_x(y)^{1/3} b(y)^{1/6}
 = \big(\sqrt{p_x(y)b(y)}\big)^{1/3} p_x(y)^{1/6}.
\]
Using reciprocal exponents $1/3$ and $1/6$ now gives
$h(x)^{1/3}$ in place of one. Every other factor uses its original
estimate from Lemma~\ref{lem:path}. Only the specified positive
old factors were divided out. We have proved
$\E_y\B_{xy}\le h(x)^{1/3}\B_x$, and averaging over $x$ gives
\eqref{eq:two-deletions}.

\subsection{Finding enough pairs}

\begin{proof}[Proof of Theorem~\ref{thm:stability}]
Let $w$ be any vertex outside the $K_{3,3}$ components whose closed
ball of radius four contains no vertex on a triangle. Some vertex
$t$ at distance two has $N(t)\ne N(w)$. Indeed, otherwise the six
edges from $N(w)$ to distance two end at precisely two vertices with
neighbourhood $N(w)$, giving a $K_{3,3}$ component.

Write $j=|N(w)\cap N(t)|\in\{1,2\}$. If $j=2$, take
$v\in N(t)\setminus N(w)$. Its two neighbours other than $t$ cannot
belong to $N(t)$, and at most one belongs to $N(w)$. This gives the
required $z$. If $j=1$ and there is no such path, each of the two
vertices in $N(t)\setminus N(w)$ is joined to both vertices of
$N(w)\setminus N(t)$. Either can serve as a new $t$ with $j=2$.
All vertices needed for \eqref{eq:two-deletions} lie in the given ball.

List all such centres $w$. Select one and its partner $t$ as above,
then discard the centres at distance at most five from either $w$ or
$t$. Repeat until the list is empty, obtaining $m$ pairs. Use distances
in the original graph throughout. Process the pairs in selection order.
No earlier deletion changes a degree or a measure anywhere in the
radius-four ball of a later centre. Its required edges persist, and
deletion cannot create triangles. Apply Theorem~\ref{thm:variable} to the final
residual graph, then integrate out the pairs in reverse order using
\eqref{eq:two-deletions}. This gives
\[
 \Z(G;W,\mu)\le\eta^{\nT(G)}\rho^m K^{|V(G)|/6}.
\]

In a cubic graph a closed ball of radius $r$ has at most
$1+3(2^r-1)$ vertices. Each vertex counted by $u(G)$ is within
distance four of a vertex on a triangle or within distance five
of a selected endpoint. Thus
\begin{equation}\label{eq:count}
 u(G)\le 138\nT(G)+188m.
\end{equation}
Taking $\delta=\max\{\eta^{1/138},\rho^{1/188}\}<1$ and applying
\eqref{eq:scale} proves the bound. Positivity of $Z(K_{3,3},H)$
gives strictness whenever $u(G)>0$. Multiplicativity gives
equality for the remaining graphs.
\end{proof}

\subsection{A uniform estimate for the rate}

The Gram representation in Section~5.1 detects dependence even if it
is supported on spins of very small mass. To quantify it we test the
centred joint density against $A^2$. All norms and inner products
in this subsection use $\mu$ or its product measures.

\begin{lemma}\label{lem:uniform}
In the notation of Sections~\ref{sec:wheel} and~\ref{sec:stability},
\[
 K\le\min\{16,1+24s\},\qquad
 1-\rho\ge \frac{s}{150\cdot39^2}.
\]
\end{lemma}

\begin{proof}
Let $i,j,k$ be independent with law $\mu$. Write
$v(x)=W(x,i)W(x,j)W(x,k)$ and $T=\E_x v(x)$. By $0\le W\le2$ and
the row identity, $0\le T\le4$, $\E T=1$ and $K=\E T^3\le16$.
Since $|A^2(x,y)|\le1$, the calculation of $\E T^2$ in
Proposition~\ref{prop:wheel} also gives
\[
 \E(T-1)^2=3s+\E_{x,y}A^2(x,y)^3\le4s,\qquad
 K-1=\E(T-1)^2(T+2)\le24s .
\]
Here and below $A^2(x,y)^3$ denotes the cube of the kernel entry.

Write $d=v-Tb$, where $b$ is the marginal density in
\eqref{eq:affinity}, and put $r=\|Ad\|_2^2$. We have $r\le4T^2$
since $\|d\|_1\le2T$ and $|A(x,y)|\le1$. On the other hand,
$\E_{j,k}d=W(\cdot,i)-b$. As $AW=-A^2$ and $A\one=0$, Jensen's
inequality gives
\[
 \E r\ge \E_i\|-A^2(\cdot,i)-Ab\|_2^2=s+\|Ab\|_2^2\ge s.
\]
The factor $T$ in the Gram representation may vanish. To retain
it, use the pointwise inequality
\[
 Tr\ge\tfrac7{25}r-\tfrac1{50}(T-1)^2 .
\]
For $T\ge7/25$ this is immediate. Otherwise, substitute $r\le4T^2$
and use $(T-1)^2-8(7-25T)T^2=(5T-1)^2(8T+1)\ge0$.
Averaging gives $\E[Tr]\ge s/5$.

Write $(f\otimes f)(x,y)=f(x)f(y)$. The Gram formula
gives $\E[T(v\otimes v)]=U$. Integrating one coordinate gives
$\E[T^2v]=B=Kb$. Consequently
\[
 L:=\E[T(d\otimes d)]=U-K(b\otimes b),\qquad
 s/5\le \E[Tr]=\langle A^2,L\rangle\le\sqrt{s}\,\|L\|_2 .
\]
In particular $s\le25\|L\|_2^2$.

Put $Q=U/K$ and $P=b\otimes b$. By $T^3\le16T$ in the formula
for $U$, we have $U(x,y)\le16(W^2)(x,y)\le32$ and $B(x)\le16$.
Thus $K(\sqrt Q+\sqrt P)\le\sqrt{16\cdot32}+16<39$ pointwise.
It follows that
\[
 \|L\|_2^2\le39^2\|\sqrt Q-\sqrt P\|_2^2
 =2\cdot39^2\,\E_x b(x)(1-h(x))
 \le6\cdot39^2(1-\rho).
\]
The equality uses $Q(x,y)=b(x)p_x(y)$, and the last step uses
$1-h\le3(1-h^{1/3})$ on $[0,1]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rate}]
By Lemma~\ref{lem:normal}, $K=\kappa(H)$. The bounds on $K$ and
the rank criterion follow from Lemma~\ref{lem:uniform} and
Proposition~\ref{prop:wheel}, with $W=1$ in the rank-one case.
Suppose now $\rank H>1$. Since $s\le1$, $C\le21/4$ and
$K^{8/9}\ge1+16s/3$, the two terms in \eqref{eq:eta} give
\[
 \eta^4\le\max\left\{\frac{1}{1+3s},
 \frac{1+21s/4}{1+16s/3}\right\}\le1-s/76 .
\]
Hence $1-\eta\ge s/304$. Put $M=150\cdot39^2$. By the lemma,
$\log K\le24s$ and $\log\max\{\eta,\rho\}\le-s/M$.
Since $24\cdot188M\le2^{30}$, \eqref{eq:count} yields
\[
 \eta^{\nT(G)}\rho^m\le
 \exp\left(-\frac{s\,u(G)}{188M}\right)\le K^{-u(G)/2^{30}}.
\]
This proves the asserted choice of $\delta$.

For the converse take the cube $Q_3=K_{4,4}$ minus a perfect matching.
Its normalized partition function is at least one by the Sidorenko
inequality for hypercubes~\cite[Theorems 2.9 and 2.14]{Hatami}.
Here is a direct check. Index both classes by $0,1,2,3$, with the
edges of equal indices missing. Fix the four spins of indices $0,1$.
The two edges between them give a probability density. The remaining
vertices split into two pairs, of left and right indices $(2,3)$ and
$(3,2)$, with identical conditional contributions. Cauchy--Schwarz
bounds the normalized partition function below by the square of the
contribution with just one such pair retained. This last graph consists
of an edge and two internally disjoint three-edge paths between its ends.
A second Cauchy--Schwarz inequality gives
\[
 \Z(Q_3;W,\mu)\ge
 \left(\E_{x,y}W(x,y)W^3(x,y)^2\right)^2
 \ge \left(\E_{x,y}W(x,y)W^3(x,y)\right)^4=(1+s)^4.
\]
Now $K\le 1+24s\le(1+s)^{24}$. Since $u(Q_3)=8$, any
admissible $\delta$ satisfies
$K^{1/6}\le (1+s)^4\le\delta^8 K^{8/6}$.
This gives $\delta\ge K^{-7/48}$.
\end{proof}

\section{Where irregularity enters}\label{sec:irregular}

We recall the calculation of Kripner et al.~\cite[Theorem 2.1 and
Lemma 3.2]{KRS} and give a separate integer check of their example.
Let $G_*$ have a triangle with vertices $v_2,v_3,v_4$, one leaf at
$v_3$ and two leaves at $v_4$. Use six spins $(r,\epsilon)$,
$1\le r\le3$, $\epsilon\in\{-1,1\}$, and set
\[
 (a_1,a_2,a_3)=(1,256,65536),\quad
 b_1=(1,0),\quad b_2=(1,1)/4,\quad b_3=(-1,2)/256.
\]
The interaction is
\[
 H_t((r,\epsilon),(s,\delta))=a_ra_s-t\epsilon\delta\langle b_r,b_s\rangle.
\]
At $t=1/2$ it is strictly positive entrywise since $\|b_r\|\le a_r$.
The two signed coordinate columns are independent and orthogonal to
the repeated column $a$. The inertia in positive, negative, zero order
is $(1,2,3)$.

Write $s_d=2\sum_r a_r^d$. Extracting the rank-one factor at a vertex
of degree $d$ gives the law $\mu_d(r,\epsilon)=a_r^d/s_d$ for the vector
$X=\epsilon b_r/a_r$. These laws are centred. In the expansion of the
product of $1-t\langle X_u,X_v\rangle$, any chosen edge set with a leaf
has expectation zero. For $G_*$ only the empty set and the triangle
remain. With $\Sigma_d=\E_{\mu_d}XX^{\mathsf T}$, independence gives
\[
 \frac{Z(G_*,H_t)}{s_1^3s_2s_3s_4}
 =1-t^3\tr(\Sigma_2\Sigma_3\Sigma_4).
\]
Indeed $\Sigma_d=(2/s_d)\sum_r a_r^{d-2} b_r b_r^{\mathsf T}$, giving
\[
 \tr(\Sigma_2\Sigma_3\Sigma_4)
 =-\frac{8\cdot22466248714}{65536\,s_2s_3s_4}.
\]
The corresponding rank-one factors on the right of \eqref{eq:sssz}
match because an edge $uv$ supplies $s_{d_u}^{1/d_u}s_{d_v}^{1/d_v}$.
Every nonempty contributing selection in a biclique has at least
four edges, so the positive third-order term already gives a violation
for small positive $t$.

For an integer check at $t=1/2$, put $M=2^{17}H_{1/2}$,
$z=Z(G_*,M)$ and $b_{rs}=Z(K_{r,s},M)$. Clearing the exponents gives
\[
 P=b_{23}^4 b_{34}^2 b_{24}^3 b_{13}^8 b_{14}^{12},\qquad
 2^{-125}<\frac{z^{24}}{P}-1<2^{-124}.
\]
Summing $6^6$ products for $z$ gives
$\lfloor 2^{135}(z^{24}/P-1)\rfloor=2008$ when the biclique sums
are evaluated by
$b_{rs}=\sum_{i_1,\ldots,i_r}(\sum_j\prod_{h=1}^r M_{i_h j})^s$.
Scaling cancels because the edge counts on both sides are $144$.

The leaves change the original degrees even though they disappear from
every surviving edge selection. At equal degrees the trace is
$\tr(\Sigma_d^3)\ge0$. As noted in~\cite[Section 5]{KRS}, even two coincident laws suffice
for a nonnegative trace, since $\tr(U^2V)=\tr(UVU)\ge0$ for positive
semidefinite $U,V$. This sign observation concerns only the leading
triangle term. Proposition~\ref{prop:wheel} controls the entire
interaction, while the induction ensures that the three vertices
of any triangle still present have a common law.

\section*{Formal verification}
The \href{https://github.com/nazeeh111/open-mathematics/tree/fcf77ec1fb4f3abcd866418fe6c95b6aceb773c1/problems/cubic-biclique/lean}{\emph{Lean 4 formalization and replay instructions}}
cover Theorems~\ref{thm:main}--\ref{thm:rate} and~\ref{thm:variable}.
The formalization also verifies the signed expansion in
Section~\ref{sec:irregular}, as well as the inertia and strict reversal
for $M=2^{17}H_{1/2}$. The cubic comparison is checked both with
the assignment sums expanded and with unordered edges on each side.

\section*{Acknowledgement}
The proof, computations, formalization and manuscript were developed
with substantial assistance from generative AI. The mathematical proof is independent of
numerical searches and computer algebra.

\end{document}